\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in,top=1.02in,bottom=1.03in,headheight=23pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{1C344D}
\definecolor{sea}{HTML}{006D70}
\definecolor{pale}{HTML}{EEF6F5}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdfauthor={Qian Peng and Peiwei Wu},
  pdftitle={Deterministic NC Perfect Matching and Well-Spread Perfect Matchings in Bridgeless Cubic Multigraphs}]{hyperref}
\renewcommand{\headrulewidth}{0.3pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{ink!35}\leaders\hrule height \headrulewidth\hfill}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\NC}{\mathsf{NC}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\bd}{\delta}
\newcommand{\len}{\operatorname{len}}
\newcommand{\fracpart}[1]{\left\{#1\right\}}

\newcommand{\Exp}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\cutvec}{\chi}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{#2}}
\title{\vspace{-2.5em}\LARGE\bfseries\color{ink}Deterministic NC Perfect Matching and\\[2pt]
Well-Spread Perfect Matchings in\\[2pt]
Bridgeless Cubic Multigraphs\vspace{-0.4em}}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 22, 2026; expanded December 25, 2026}
\begin{document}
\maketitle
\vspace{-1.1em}
\begin{abstract}
In every bridgeless loopless cubic multigraph, logspace-uniform
deterministic $\NC$ constructs a perfect matching meeting each three-edge
cut once and each four-edge bond in zero or two edges, with any one
edge required or forbidden. Here a bond is an inclusion-minimal nonempty cut.
For the three-edge condition alone we can forbid any two edges.
An eight-vertex example rules out that guarantee for both conditions together.
The circuits have polynomial size and polylogarithmic depth and use no
matching oracle. Known sequential algorithms take
$O(n\log^4 n)$ time for the three-edge condition without prescriptions
and $O(n^3)$ time for the joint conditions with one required edge.
Avoiding a specified matching of unrestricted size is equivalent under
$\NC$ reductions to general perfect matching, even on simple cubic
hosts with no cut of size at most four separating two sets of order
at least three.

The main step is to pack local reductions that preserve bridgelessness.
We certify alternating deletions by short walks that tolerate one further
edge failure. When too few deletions are available, nested cut witnesses
force two small regions with interchangeable boundaries. Exact prefix
counts let us pack the reductions without listing all certificates.
We then combine matchings across three-edge cuts and handle crossing
four-edge bonds by composing tables of feasible port pairs around a cycle.
\end{abstract}

\section*{Introduction}
Petersen's theorem guarantees a perfect matching in every bridgeless
cubic graph~\cite{petersen}. A single reduction can check the entire
graph for a new bridge. Many reductions that pass this test individually
can destroy one another's alternate routes. How much can one safely
simplify in parallel? We give a local test and prove that every maximal
packing of the resulting reductions removes an inverse-polylogarithmic
fraction of the vertices.

Write $\bd_G S$ for the edges with exactly one endpoint in $S$.
Parallel copies have distinct labels. A perfect matching $M$ is
\emph{well-spread} (a WSPM) if $|M\cap\bd_G S|=1$ whenever
$|\bd_G S|=3$~\cite{gs25,gs26}. Thus rounding the fractional perfect
matching $x_e=1/3$ to $M$ preserves every three-edge cut sum.

\begin{theorem}[Deterministic parallel Petersen theorem]\label{thm:main}
There is a logspace-uniform family of deterministic Boolean circuits of
polynomial size and polylogarithmic depth that, given a bridgeless loopless
cubic multigraph, outputs a perfect matching. It can output a WSPM, and in
either case one specified edge may be required or forbidden.
\end{theorem}

Two strengthenings address different constraints. Theorem~\ref{thm:two}
allows a WSPM to avoid any two labels. We anchor one exclusion at
the root of a tree of cuts. The other rules out at most one of the
three choices at each successive cut. Theorem~\ref{thm:four} keeps
the single-edge option and ensures that the complementary $2$-factor
meets every three- and four-edge bond. An eight-vertex graph shows
that these two strengthenings cannot in general be combined.
Theorem~\ref{thm:boundary} places a limit on what one can expect
from excluding many labels. Even deciding whether a perfect matching
avoids a given matching of unrestricted size would give general perfect
matching decision in the same parallel model. This holds when all
perfect matchings of the host already obey both cut conditions.

A \emph{bond} is an inclusion-minimal nonempty cut. In a connected
graph this means that each shore induces a connected graph.
Every three-edge cut here is a bond. Otherwise it would contain a
two-edge cut, and their symmetric difference would be a one-edge cut.
A four-edge cut, however, can be the disjoint union of two two-edge cuts.
This distinction is necessary even with a single prescription.
On an eight-cycle double every other edge. Requiring one of the four
single edges forces all four into the matching. They form a cut,
but any two of them already disconnects the graph.

The constructive guarantees need neither costs nor an expansion promise.
Our bounds concern
parallel depth and polynomial total size. They give no near-linear work
bound. For cubic graphs with bridges, every bridge cuts off an odd
number of vertices in its component and is compulsory in a perfect
matching. Two such obligations at a vertex are incompatible.

\subhead{Related work}
Frink's reduction~\cite{frink} underlies the sequential algorithms of
Biedl, Bose, Demaine and Lubiw~\cite{bbdl}. They obtain $O(n\log^4 n)$
time in general and linear time in the planar case. Diks and
Sta\'nczyk~\cite{ds} give an $O(n\log^2 n)$ algorithm for biconnected
cubic graphs. Gawrychowski and Wasylkiewicz~\cite{gw} find an ordinary
perfect matching in a bridgeless cubic multigraph in $O(n\log n)$
sequential time.

For ordinary matchings the two-edge exclusion property goes back
to Sch\"onberger~\cite[Theorem~4.1]{ks} and is the cubic case of
Plesn\'ik's theorem~\cite[Theorem~1]{plesnik}. Biedl et al.~\cite{bbdl}
use this freedom for ordinary matchings, including in graphs whose
bridge tree is a path. The fractional argument of Kaiser, Kr\'al' and
Norine~\cite{kkn} gives two-edge avoidance even for a WSPM. In a
convex decomposition of the uniform vector into perfect matchings,
every three-edge cut has expected intersection one and every term
meets it at least once. The expected number of matched labels among
two specified ones is $2/3$, so a positive-weight term avoids both.
This proof gives no parallel procedure for choosing a term.

Boyd, Iwata and Takazawa~\cite[Corollary~4.3]{bit} find a maximum-weight
WSPM in $O(n^3)$ time, which also gives two-edge avoidance by penalizing
the two labels. Without weights, Ghanbari and \v{S}\'amal give an
$O(n\log^4 n)$ sequential construction, first for $3$-edge-connected
cubic graphs~\cite{gs25} and then for all bridgeless cubic
multigraphs~\cite[Theorem~1]{gs26}. The latter algorithm reduces
along two-edge cuts and glues the pieces in reverse order. Its
prescribed-edge routines for $3$-edge-connected pieces are
Theorem~10 and Corollary~11 of~\cite{gs26}.

Kaiser and \v{S}krekovski~\cite{ks} proved that a $2$-factor can
meet all three- and four-edge bonds and omit a specified edge.
Boyd, Iwata and Takazawa~\cite[Theorem~5.4 and Corollary~5.5]{bit}
give an $O(n^3)$ algorithm. Their recursion splits off a minimal
four-edge shore and adapts the next graph to its feasible pairs.
We use the cyclic structure of interlaced cuts from~\cite{ks}
to fix the entire decomposition before computing any matching.
Only one of three partitions needs to be communicated up a four-edge
boundary, even when the decomposition has linear height.

For general graphs, Karp, Upfal and Wigderson~\cite{kuw} and Mulmuley,
Vazirani and Vazirani~\cite{mvv} gave randomized parallel algorithms.
The deterministic quasi-$\NC$ results of Fenner, Gurjar and
Thierauf~\cite{fgt} and Svensson and Tarnawski~\cite{st} concern
bipartite and general graphs, respectively. For general simple graphs with polynomially bounded integer costs,
Peng and Wu~\cite[Theorems~1--2]{pw} give quasi-$\NC^2$ for
minimum-cost perfect matching. For a supplied matching, their polynomial-size $\NC^3$
search returns one minimum-cost simple augmentation or certifies
maximum cardinality. It assumes zero cost on matched edges and positive
polynomially bounded integer costs on new edges. Dahlhaus and
Karpinski~\cite{dkdense,dkreg} established the hardness of unrestricted
cubic matching under $\mathsf{AC}^0$ reductions and studied parallel
construction in dense graphs. Sharan and Wigderson~\cite{sw} gave
a deterministic parallel algorithm for bipartite cubic graphs.
Chatterjee, Ghosh, Gurjar, Raj and Thierauf~\cite{cggrt} give deterministic
$\NC$ for bipartite matching. Other $\NC$ constructions include those
of Anari and Vazirani~\cite{av} for planar graphs and Eppstein and
Vazirani~\cite{ev} for graphs excluding a fixed one-crossing minor.

For simple regular graphs of even order, Peng and Wu~\cite[Theorem~6]{pw} give a parallel
construction under inverse-polylogarithmic normalized edge expansion
and a lower bound of the degree on every odd cut. In degree three the
odd-cut bound follows from bridgelessness. Expansion can still be
arbitrarily poor. We use expansion only for an existence argument on
pieces of a residual graph. Section~\ref{sec:parallel} adapts the
proposal method of~\cite{pw} to descriptions with repeated visits to the
same vertex. We give all arguments needed here, including the selection
procedures. In particular the proof is independent of the matching algorithms
in~\cite{cggrt,pw}. It uses no matching or flow oracle.

The companion Lean~4 development proves existence with one prescribed
or forbidden label for connected inputs in Theorem~\ref{thm:main}.
The circuit bounds, both strengthenings and the reduction for
unrestricted exclusions are proved here on paper.

\subhead{Why a second kind of reduction is needed}
Delete one alternating half of an even cycle. The retained half pairs all
its vertices, now of degree two, so suppression makes a smaller instance
from which matchings lift easily. Even the choice between the two halves
can be illusory. Number the Petersen graph by an outer pentagon
$0,1,2,3,4$, spokes $i(i+5)$ and an inner pentagon with step two.
On the cycle
\[
                  2,3,4,9,6,8,5,7,2
\]
either alternating deletion leaves $01$ a bridge. When the deleted half
contains $23$, the only surviving edge out of $\{0,3,4,5,8\}$ is $01$.
For the other half the same holds for $\{0,4,5,7,9\}$. Our test asks
for short walks joining the endpoints of each deleted edge even after
one additional edge failure.

Suppose a maximal packing leaves almost all vertices untouched. Split
the remainder into expanding pieces and mark vertices that lost edges.
On a shortest even cycle of unmarked vertices, a failed deletion yields
a small cut witness. For each half we minimize the number of cut edges
outside that half, breaking ties by shore size. Each chosen witness
contains a mark. Those for distinct cycles nest or are disjoint, yet a
long chain might reuse the same marks.
Comparing the two halves of each cycle then bounds the cut sizes along
the chain. Two intervening regions must agree at their boundaries, so
replacing the larger by the smaller contradicts maximality. The circuits
never compute the pieces or the greedy sequence of shortest cycles.

\section{Local reductions and their inverses}\label{sec:local}
Let $n$ be the initial order, $N=n+2$ and $h=\lceil\log_2 N\rceil$.
We keep these parameters fixed. The $3n/2$ positions of the input edge list
are the labels. Endpoints in $[n]$ and the optional prescribed labels
use $O(h)$ bits each. The output is an incidence bit per input position.
We use bounded-fan-in Boolean circuits. Invalid inputs are outside the
promise, and an empty graph needs no output bits. All degrees and cut sizes count
multiplicity. A cycle is simple, with a parallel pair allowed as a cycle
of length two. A \emph{shore} is a nonempty proper vertex set. Unless
a subscript is needed, $\bd$ refers to the current graph. We work in each
connected component separately. A three-edge cut can split only one
component, since every nonempty cut has size at least two.

\subsection{Small instances and one prescribed edge}\label{sec:small}
We first construct an ordinary matching with a specified label.
Section~\ref{sec:spread} then imposes the three-edge equations on the original graph.
Intermediate reductions need preserve only the ordinary matching problem.

We use a polynomial-time routine on graphs of polylogarithmic order.
We recall the alternating-forest proof of Edmonds' algorithm~\cite{ed},
including the sufficiency direction of Tutte's criterion~\cite{tutte},
to specify everything required of the routine.

Start with the empty matching. For the current matching, make each exposed
vertex an outer root. Forest levels alternate between outer and inner.
Whenever an outer node has an unreached neighbor, add that neighbor as an
inner child and its mate as an outer grandchild. This is possible since
all exposed nodes are roots and all reached matched pairs occur together.
An edge between distinct outer nodes in different trees gives an augmenting
path through their roots. If the two nodes belong to the same tree, their
least common ancestor is outer, since every inner node has just one child.
The branches from that ancestor and the edge form an odd cycle.

Contract this cycle to one outer node, keeping the ancestor's parent and
all off-cycle subtrees. Drop loops and keep the preimages of other edges.
The ancestor is the base of the cycle. Only its matching edge, if any,
leaves the cycle. Inner cycle nodes have no off-cycle child. Thus the
forest invariants persist, and every contracted node represents a connected
odd set. Each such set admits an internal matching leaving any given
vertex exposed. Indeed, omit the cycle child containing that vertex, pair
the other children consecutively along the remaining path, and use the
corresponding edge endpoints to specify the exposed vertices recursively.

After an augmentation in the quotient, expand in reverse order, using the
new matching edge at each used node to specify its exposed vertex. An unused
node may keep its old interior matching. The matching size increases by
one, since a contracted set of order $s$ always contributes $(s-1)/2$
internal edges. Restart the search. If there is no move, delete the set $S$
of inner nodes, all singletons. Each outer node now gives a separate odd
component of the original graph $J$, with no edge to an unreached node.
The number of outer nodes minus $|S|$ equals the number of exposed roots.
Any matching leaves at least $o(J-S)-|S|$ vertices exposed, where $o$
counts odd components. This proves optimality and shows that
$o(J-S)\le |S|$ for all $S$ suffices for a perfect matching. Growth reaches
new vertices, contractions reduce the node count, and there are at most
$|V(J)|/2$ restarts after augmentations. Scanning the edges at each move
therefore takes polynomial total time.

In a bridgeless cubic graph $G$, every odd set has at least three cut
edges, since $|\bd S|\equiv |S|\pmod{2}$. To require the edge $uv$, put
$J=G-\{u,v\}$. The odd components of $J-S$ receive at least three edges
each from $S\cup\{u,v\}$, so
\[
       3o(J-S)\le 3|S|+4.
\]
The count $o(J-S)$ has the parity of $|S|$, since $|V(J)|$ is
even. Hence $o(J-S)\le |S|$. Append $uv$ to a perfect matching of $J$.
To forbid $uv$, require another labelled edge at $u$. In a large graph we
protect both endpoints until the local solver applies. We allow up to
four protected vertices for the application in Section~\ref{sec:two}.

\subsection{Small shores and boundary signatures}\label{sec:shore}
Fix the integer bounds
\begin{equation*}
\begin{aligned}
 L&=256h, & k&=h^4, & K&=k(L+2),\\
 P&=8K, & R&=100k^2(L+2), & b_0&=128 .
\end{aligned}
\end{equation*}
Solve components of order at most $2P$ directly. For a larger connected
graph enumerate every shore $X$ with $|X|\le P$ and $|\bd X|\le b_0$.
Deleting a list of at most $b_0$ labelled edges leaves at most $b_0+1$
components. Compute them by Boolean matrix powering, take all unions, and
check the actual size and cut. Deleting $\bd X$ shows that this list covers
even disconnected shores. Its size is polynomial because $b_0$ is constant.

\subhead{Two ports}
If $|\bd X|=2$, remove $X$ and its cut edges and join the two exterior
endpoints by a new edge. Both sides are connected, as each component
needs two exits. The exterior endpoints are distinct, since a common
endpoint would have a bridge to the rest of the exterior. The new edge
has an alternate path in the exterior. A bridge elsewhere would lift to
a bridge in the old graph by putting $X$ on the side containing both
endpoints of the new edge. The order of $X$ is even and at least two.
A matching uses both ports or neither by parity. Both patterns exist
by requiring or avoiding the first port in Section~\ref{sec:small}.
Store a local interior solution for each pattern. Use both ports precisely
when the new edge is matched.

\subhead{Three ports}
If $|\bd X|=3$ and $|X|\ge3$, contract $X$ to one vertex and discard
loops. Cuts lift, so the quotient is bridgeless and cubic. For each
possible matched port let $u$ be its endpoint in $X$. In $J=G[X]-u$
the odd components of $J-S$ have at most $3|S|+4$ edges to the rest
of $G$, since at most two go to $u$ and at most two leave $X$.
The parity argument of Section~\ref{sec:small} applies to this even-order
$J$. Thus all three one-port patterns lift.

\subhead{Substitution}
Number the $b$ cut edges as ports $1,\ldots,b$, keeping their inside
endpoints. The following data constitute the signature of $X$.
\begin{enumerate}
\item Record $b$ and the family $\mathcal M_X$ of usable port sets.
A set is usable when its inside endpoints are distinct and deleting
those vertices from $G[X]$ leaves a perfect matching. Keep one such
matching as auxiliary data for each usable set.
\item Let $\pi_X$ be the partition of the ports by connectivity of their
inside endpoints in $G[X]$. Record $\pi_X$ and the set
\[
 \mathcal D_X=\{\pi(G[X]-f):f\in E(G[X])\}
\]
of resulting partitions after a single internal edge deletion, dropping
multiplicities. Here $\pi$ uses the same port endpoints throughout.
\end{enumerate}
Attach a distinct leaf terminal to the inside endpoint of each port.
Then $\mathcal M_X$ is exactly the matching pattern of Eppstein and
Vazirani~\cite[\S~2]{ev}. A matching covering $X$ uses the leaf edges
of precisely one usable port set, and every usable set arises this way.
The extra data $\pi_X$ and $\mathcal D_X$ record connectivity before
and after one internal edge failure so that substitution preserves
bridgelessness.

With no internal edge, $\mathcal D_X=\varnothing$. With at least one it is
nonempty, even if it is just $\{\pi_X\}$. This distinction matters when
comparing models. No component inside $X$, originally or after one
internal deletion, can lack a port. Such a component would contradict
connectivity or bridgelessness of $G$.

The number of signatures, over all eligible port counts, is at most
\[
 Q=\sum_{b=1}^{b_0}2^{2^b}\,b^b\,2^{b^b}.
\]
This constant serves only in the proof. For each numbering we try the
$2^b$ matching patterns using the small solver. Encode each partition by
the least port in each port's block. Compare the two lists of deletion
outcomes by testing membership in both directions, using at most one entry
per internal edge on either side. There is no enumeration of $b^b$
partitions. All computations per shore take polynomial time in $P$ with
constants depending on $b_0$.

If a candidate $Y$ with $|Y|<|X|$ has the same signature under some
numbering, replace $G[X]$ by a fresh copy of $G[Y]$, attaching corresponding
ports to the old exterior. This keeps all degrees three. To test connectivity
with no failure, with an exterior failure or with a port failure, one can
contract every block of $\pi_X$ to a vertex and keep the surviving port
edges. Each block represents a nonempty connected set even if a port
fails. For a failure in the copy, the resulting partition occurs for
some failure in $G[X]$, and no component is invisible at the ports.
Thus the new graph is connected and bridgeless. Its perfect matchings
lift using $\mathcal M_X$. The model may overlap $X$ or another reduction,
since we store a copy before changing anything.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.99cm,y=0.93cm,line cap=round,line join=round,
 vertex/.style={circle,fill=ink,inner sep=0pt,minimum size=4.6pt},
 rail/.style={draw=ink,line width=0.95pt},
 use/.style={draw=sea,line width=2.2pt},
 port/.style={font=\small,text=ink}]
\foreach \origin/\last/\name in {0/3/X,8.05/1/Y}{
 \begin{scope}[shift={(\origin,0)}]
   \pgfmathsetmacro{\rightx}{1.12*\last}
   \draw[fill=pale,draw=sea!58,rounded corners=6pt,densely dashed]
      (-.47,-.40) rectangle (\rightx+.47,1.56);
   \node[text=ink,font=\small] at (\rightx/2,1.91) {$\name$};
   \foreach \i in {0,...,\last}{
     \draw[rail] (1.12*\i,0)--(1.12*\i,1.16);
   }
   \draw[rail] (-1.02,0)--(\rightx+1.02,0);
   \draw[rail] (-1.02,1.16)--(\rightx+1.02,1.16);
   \draw[use] (-1.02,1.16)--(0,1.16);
   \draw[use] (\rightx,1.16)--(\rightx+1.02,1.16);
   \draw[use] (0,0)--(1.12,0);
   \ifnum\last=3
     \draw[use] (1.12,1.16)--(2.24,1.16);
     \draw[use] (2.24,0)--(3.36,0);
   \fi
   \foreach \i in {0,...,\last}{
     \node[vertex] at (1.12*\i,0) {};
     \node[vertex] at (1.12*\i,1.16) {};
   }
   \node[port,left] at (-1.02,1.16) {$1$};
   \node[port,right] at (\rightx+1.02,1.16) {$2$};
   \node[port,left] at (-1.02,0) {$3$};
   \node[port,right] at (\rightx+1.02,0) {$4$};
 \end{scope}
}
\draw[ink,line width=0.95pt,-{Stealth[length=5pt]}] (5.05,.59)--(6.35,.59);
\node[above,font=\small,text=ink] at (5.70,.68) {replace};
\node[below,font=\small,text=ink] at (5.70,.21) {lift};
\draw[ink,line width=0.95pt,-{Stealth[length=5pt]}] (6.35,.35)--(5.05,.35);
\end{tikzpicture}
\caption{Two ladder shores with the same signature. Both allow no ports,
all four, or a pair on one side of the rectangle. The thick edges give
the pattern $\{1,2\}$. Both ladders stay connected after any one internal
edge deletion. The replacement saves four vertices.}
\label{fig:ladder}
\end{figure}

\subsection{Certified deletion on an even cycle}\label{sec:cert}
Let $C$ be a cycle of even length $4\le \ell\le L$, and let $F$ be one
of its two alternating halves. For each $e=uv\in F$, oriented by vertex
label, a certificate specifies the following walks, each of length at most $R$.
\begin{itemize}
\item A walk $W_e$ from $u$ to $v$ in $G-F$.
\item For every step $j$ of $W_e$ with edge label $f$, a walk $W_{e,j}$
from $u$ to $v$ in $G-F-f$.
\end{itemize}
A repeated edge gets a separate slot at each occurrence. To see why the
certificate works, fix any surviving edge $f$. The endpoints of $e$ are
joined in $G-F-f$ by $W_e$ if it avoids $f$, and by a second walk
otherwise. Any route in $G-f$ can therefore be rerouted in $G-F-f$.
The same argument without a failure proves connectivity of $G-F$.

Suppress the vertices of $C$, which now have degree two. The retained
cycle edges pair all suppressed vertices with one another. On each
maximal path between surviving vertices the internal vertices are
therefore even in number. Replace the odd-length path by a labelled
edge. To lift a matching, take the odd positions on the path if this
edge is used and the even positions otherwise. A component entirely
of degree two has even order and is matched around its cycle.
A bridge after suppression would yield a bridge along its old path.
A loop at a surviving cubic vertex would force its third edge to be
a bridge. Thus suppression produces a loopless bridgeless cubic graph,
or finishes the component.

\subsection{Simultaneous reductions}\label{sec:batch}
The \emph{support} of a shore reduction is $X$, and that of a cycle
reduction is the set of vertices on the cycle and on all its walks.
The \emph{footprint} is the closed neighborhood of the support in
the current graph. The smaller model in a substitution is stored as
data and contributes no vertices to the footprint. A common bound on
footprint size is
\[
 b_* = 4(P+L+L(R+1)^2)=\polylog N .
\]
Pack reductions with disjoint footprints, each avoiding the protected
vertices. First do the shore reductions. Their exteriors at the ports
are untouched by all other reductions, and all certificates survive.
Indeed the shore operations can be checked in any serial order. Every
later interior and its incident ports are intact, and the signature
of a copied model depends only on its stored interior and port ends.
Now delete the chosen halves simultaneously. Every bypass avoids all
other deleted halves, so the rerouting argument still works for a
single failure anywhere. The retained halves again pair all vertices
to be suppressed. Suppress them together and save the inverse maps.
At least one vertex disappears per reduction, and every edge whose endpoints are protected
survives with its matched status unchanged in both directions.

To find the paths, direct each surviving edge both ways. An arc
entering a degree-two vertex has a unique successor leaving by the
other edge. Pointer doubling finds terminals and distances on paths.
In an all-degree-two component choose the least label, orient it by its
endpoints and break the cycle there to determine parity. These operations
and the inverse maps use deterministic $\NC$.

\section{Progress from cut witnesses}\label{sec:progress}
The central point is that \emph{any} maximal packing suffices. We first
derive a density estimate, then bound the number of cycles that could
lack a certificate. All choices of pieces, cycles and cut witnesses
in this section are for the proof alone.

\subsection{Expansion after removing the packing}\label{sec:pieces}
\begin{lemma}[Progress]\label{lem:progress}
For all sufficiently large $N$, in each connected current graph of order
$m>2P$, the footprints of a maximal packing as in
Section~\ref{sec:batch} cover $\Omega(m/h)$ vertices. In particular
there are $\Omega(m/(h b_*))$ packed reductions.
\end{lemma}

Let $B$ be the union of the packed footprints and the at most four
protected vertices, and put $Z=N_G[B]$. In $G-Z$, repeatedly split a
piece along any cut of size less than $1/k$ times the smaller side's
order. At termination every piece $H$, including any singleton, satisfies
\begin{equation}\label{eq:exp}
 |\bd_H S|\ge k^{-1}\min\{|S|,|V(H)\setminus S|\}.
\end{equation}
Charge the split edges evenly to the smaller side. Each vertex is
charged less than $1/k$ at most $h$ times, as its piece at least halves
on each charge. At most $mh/k$ edges go between pieces.

Mark vertices of degree less than three in their piece, and let $d$ be
the total number of marks. Then
\begin{equation}\label{eq:marks}
 d\le 3|Z|+2mh/k.
\end{equation}
A set of unmarked vertices is called \emph{clean}. Its cut in its piece
is its full cut in $G$. A reduction supported in a piece, even one using
marks, would have footprint disjoint from $B$ by the removal of $Z$.
Maximality excludes every such reduction. In particular the graph on
clean vertices is simple and triangle-free. A parallel pair would give
a two-port shore, and a triangle a three-port shore. A triple edge
would constitute an entire component of order two.

\subhead{Density without short even cycles}
A simple triangle-free subcubic graph of order at most $N$ with no even
cycle of length at most $L$ has at most $5/4$ as many edges as vertices.
Indeed, grow a ball about any vertex. There is a radius at most $64h$
at which the ball has at most $1/20$ as many outgoing edges as vertices.
Otherwise each step increases its order by a factor greater than $1+1/60$,
and $(1+1/60)^{64}>2$.

In the subgraph induced by this ball, each nontree edge of a breadth-first
tree gives a fundamental cycle of length at most $128h+1$, necessarily
odd. Two such cycles sharing a tree edge have tree paths intersecting
in a nonempty path of edges. Cancelling this common path gives a simple
even cycle of length at most $256h$. If they share a vertex, the degree
bound forces a shared edge, necessarily a tree edge. Thus all the
fundamental cycles are vertex-disjoint and have length at least five.
A ball of order $s$ contributes at most $s-1+s/5$ internal edges and
$s/20$ outgoing edges. Remove it and iterate on the induced remainder.
Counting each edge when its first endpoint is removed proves the estimate.

\subhead{Reducing progress to a count of cycles}
In each piece, repeatedly take a shortest even cycle in the graph induced
by the remaining clean vertices and remove its vertices, stopping if the
shortest length exceeds $L$ or no even cycle remains. Denote the cycles
in choice order within a piece by $C_i$ and their total number by $a$.
The $u$ vertices remaining across all pieces induce at most $5u/4$
edges by the density estimate. At least $u/2$ edges thus leave these
vertices in $G$. The other $m-u$ vertices can receive at most $3(m-u)$
edges. Consequently
\begin{equation}\label{eq:count}
                m\le 7(|Z|+d+La).
\end{equation}
We will prove $a\le 2(Q+2)d$. To see the precise consequence, put
$A=1+2L(Q+2)$. Equations~\eqref{eq:marks} and~\eqref{eq:count} then give
\begin{equation}\label{eq:absorb}
 m\le 7(1+3A)|Z|+14Amh/k.
\end{equation}
For instance $h^2\ge 2^{16}(Q+2)$ makes the last term at most $m/2$.
Thus $|B|\ge |Z|/4=\Omega(m/h)$ with an absolute constant.
In fact $|B|\ge m/[56(1+3A)]$.
For fixed $Q$ this lower bound tends to infinity with $h$ since
$m>2P$. Subtracting at most four protected vertices preserves the bound
up to an absolute factor. Division by $b_*$
proves the second assertion once the cycle bound is established.

\subsection{Small witnesses and uncrossing}\label{sec:witnesses}
Fix a piece $H$ and one alternating half $F$ of $C_i$. A witness to
failure is a set $X\subset V(H)$ satisfying
\begin{equation}\label{eq:witness}
       \bd_H X\cap F\ne\varnothing,
       \qquad c_F(X):=|\bd_H X\setminus F|\le 1.
\end{equation}
Suppose no such set exists. Then in $H-F$ the endpoints of every edge
of $F$ are joined, even after the deletion of any one more edge.
Otherwise the component of a separated endpoint is a witness.

These connections have short paths. After deleting $q\le L+1$ edges in
$H$, any ball of size $s$ between $2kq$ and $|V(H)|/2$ has at least
$s/k-q\ge s/(2k)$ surviving outgoing edges by~\eqref{eq:exp}. Its order
grows by a factor at least $1+1/(6k)$. Below this threshold the ball
gains at least one vertex per step until it exhausts its component.
After $2kq+12kh+2$ steps it has either exhausted its component or exceeded
half the piece, since $(1+1/(6k))^{12k}>2$. Two balls grown from connected
vertices then intersect. In particular all the needed walks have length
at most
\[
          R_0=2\big(2k(L+1)+12kh+2\big)\le R.
\]
Taking first paths and then a path for each additional failure would
give a certificate supported in $H$, contrary to maximality. Thus each
half has a witness.

If $|V(H)|>4K$, use the smaller shore of each witness cut. Its order
is at most $K$ by~\eqref{eq:exp} and~\eqref{eq:witness}. Otherwise fix
one common root of $H$ and take the shore avoiding it. Of the admissible
witnesses for each half choose one minimizing $c_F$, then order. Write
$X_i^0,X_i^1$ for the choices. Both have size at most $4K$ and split
$C_i$. Each other chosen cycle lies wholly inside or wholly outside
each witness, since it is edge-disjoint from $F$ and crosses a cut an
even number of times.

For tight odd cuts, parity determines which uncrossing to use in the
proof of~\cite[Lemma~3.1]{pw}. Here we must preserve the split of each
cycle, up to complementation. The positions of the two cycles determine
the choice.

\begin{lemma}[Nesting across different cycles]\label{lem:nest}
Let $X,Y$ be chosen witnesses for $C_i,C_j$ respectively, $i\ne j$.
If $V(C_j)\subseteq X$, then $Y\subsetneq X$. If neither witness contains
the other's cycle, they are disjoint.
\end{lemma}
\begin{proof}
Let $F_i,F_j$ be the corresponding halves. The sum of ordinary cut
sizes cannot increase on passing to intersection and union, or to the
two differences. This follows by checking the contribution of each
edge. Assign the new shores to indices as in the table, interchanging
$i,j$ first in the asymmetric case if necessary.
\[
\begin{array}{lcc}
\text{Containment of the other cycle} & \text{new shore for }i
                                      & \text{new shore for }j \\ \hline
\text{neither} & X\setminus Y & Y\setminus X\\
\text{both} & Y\setminus X & X\setminus Y\\
V(C_j)\subseteq X,\quad V(C_i)\cap Y=\varnothing
 & X\cup Y & X\cap Y
\end{array}
\]
Each assigned shore cuts its own cycle in the original split or its
complement. Thus we subtract the same numbers of $F_i$ and $F_j$
edges as before, and the sum of costs cannot increase either.

Any new shore of cost at most one is admissible. This is immediate
under the common-root rule. In a large piece even the union has size
at most $2K<|V(H)|/2$, and expansion bounds its order by $K$ if its cost
is at most one. A new cost of two would require two old costs of one
and a new cost of zero, contradicting minimality for the latter index.
Both new costs must therefore equal the corresponding minima. In the
first two rows any overlap decreases the sum of the orders, contrary to
minimality. This excludes the second row entirely. In the third row
minimality for $j$ gives $Y=X\cap Y$, a proper subset of $X$ because
$Y$ splits $C_j$.
\end{proof}

\subsection{Attachments to a shortest even cycle}\label{sec:attach}
We next rule out a chosen witness entirely free of marks. The local obstruction
is that three attachments sufficiently close together yield an even
cycle shorter than the one just chosen. We formulate the argument
also for two exceptional edges, as we will need it for a difference
of witnesses.

Fix $C=C_i$ of length $\ell$. All paths used to contradict minimality
must use clean vertices still available when $C$ was chosen. We count
exits in the full graph $G$, including exits to earlier cycles or marks.
Let $U$ be a nonempty set of clean vertices in $H$ inducing a
connected graph and disjoint from \emph{every} chosen cycle, with $t$ edges to $C$ and
$b\le2$ edges to the rest of the graph outside $U\cup V(C)$. All its
vertices are still present at termination, so $G[U]$ has no even cycle
of length at most $L$. The density estimate gives
\begin{equation}\label{eq:attach}
 3|U|-t-b=2|E(G[U])|\le 5|U|/2,\qquad |U|\le 2(t+b).
\end{equation}
The $t$ attachment ends on $C$ are distinct by cubicity. Also
$|U|\le 2(L+2)\le P$. Any such set with cut size at most three must
be a singleton. Cuts of size zero or one are impossible in $G$, and
any larger set with cut size two or three is reducible.

\subhead{Three close attachments}
Suppose three attachment ends in $U$ lie in a tree in $G[U]$ at
pairwise tree distances at most $r$. Repetitions are allowed. Number
the vertices of $C$ consecutively and root the tree. To each attachment
assign the parity of its cycle position plus its tree depth. Two agree,
so the tree path between their inside ends, extended by the two
attachment edges, has the parity of either joining arc on $C$.
Using the shorter arc gives an even cycle of length at most
$r+2+\ell/2$. In particular
\begin{equation}\label{eq:triple}
        r+2<\ell/2 \quad\Longrightarrow\quad
        \text{such a triple is impossible}.
\end{equation}

If $\ell\ge32$ then $t\le2$. Otherwise traverse a spanning tree of
$G[U]$ twice, listing the $t$ attachments cyclically at their first
visits, with ties together. The gaps between successive occurrences sum
to $2(|U|-1)$. Some two successive gaps have sum at most twice their
average. The three corresponding points have pairwise distances bounded by
\begin{equation}\label{eq:gaps}
 r\le\frac{4(|U|-1)}{t}
 \le 8+\frac{8b-4}{t}
 \le 8+\frac{12}{t}\le12 .
\end{equation}
The last two inequalities use $b\le2$ and $t\ge3$.
Thus $r+2\le14<16\le\ell/2$, contradicting~\eqref{eq:triple}.
For $|U|=1$ the distances are zero.

\subhead{Chords and two-edge ears}
Consider a chord or a path of length two with distinct ends on $C$
and its internal vertex outside $C$ (a two-edge ear). For $\ell\ge8$,
a chord joins positions of the same parity and an ear joins opposite
parities. Otherwise the shorter arc closes a shorter even cycle.
Each arc is strictly longer than the external path, by these parities
and the absence of triangles and parallel edges.

For $\ell\ge10$ there is at most one such path among the available
clean vertices. Two ears through one vertex would give three attachments
at distance zero, impossible by~\eqref{eq:triple}, whose parity proof
needs only the indicated tree and $C$. In all other cases two distinct
paths are disjoint by cubicity. If their ends interlace, either choice
of alternate intervening arcs joins the paths into an even cycle. Indeed
each external path has parity opposite to the difference of its endpoint
positions, so the two parity changes cancel. One choice uses at most
$\ell/2$ arc edges and at most four external edges. If the ends do not
interlace, replace two disjoint arcs, each joining one path's own ends,
by those paths. Both replacements shorten the cycle and together they
preserve parity. Either case contradicts shortest even length.

\begin{lemma}[At most one exterior edge]\label{lem:one}
Under the hypotheses of this subsection, if $\ell\ge10$ and $b\le1$,
then $U$ consists of one vertex with $t=2$ and $b=1$.
\end{lemma}
\begin{proof}
For $\ell\ge32$, the bound $t\le2$ gives a cut of size at most three,
which proves the assertion. Now $10\le\ell<32$ implies
$|U|\le 2(\ell+1)\le64<L$, so $G[U]$ has no even cycle at all. Its
cycles are vertex-disjoint. Indeed two intersecting cycles in a subcubic
graph share an edge. Taking one cycle and a path on the other that meets
it only at its ends gives three internally disjoint paths between two
vertices. Two have the same parity. Each cycle in $U$ is therefore odd,
of length at least five.

At most one vertex has two attachments to $C$, by the ear bound, and
none has three. If $G[U]$ is a tree of order at least two, each leaf
except possibly the endpoint of the sole exterior edge has two
attachments. The tree must be a path with the exceptional endpoint at
one end. The neighbor of the other end has an attachment, even when
the path consists of a single edge. This violates~\eqref{eq:triple}
with $r=1$.

If there is a cycle, contract each cycle to a point, giving a tree.
Root it at the image of the endpoint of the exterior edge if present,
and anywhere otherwise. Choose a cycle node farthest from the root among
cycle nodes. On the original cycle, except possibly at one position
towards the root or the exterior edge, every position has a direct
attachment or a hanging tree with no exterior edge. Every hanging tree
has a leaf with two attachments, so there is at most one such tree and
it cannot branch away from the cycle. A chain of more than one vertex
has an attachment next to its terminal leaf, again impossible.
Among at least four consecutive nonexceptional positions, either three
consecutive ones have direct attachments, or a hanging leaf is next
to a position with a direct attachment. Both violate~\eqref{eq:triple}
with $r=2$. Only the singleton remains, with the stated parameters
by cubicity and~\eqref{eq:triple}.
\end{proof}

\subsection{Every chosen witness contains a mark}\label{sec:leaf}
Suppose some chosen witness $X_i^s$ is clean. Among the clean witnesses
chosen in Section~\ref{sec:witnesses}, take an inclusion-minimal one $X$.
It misses every other chosen cycle. Indeed, it cannot split such a cycle,
and if it contained one, Lemma~\ref{lem:nest} would put both of that
cycle's chosen witnesses strictly inside $X$. They would be clean as well,
contrary to minimality. Write $C,F$ for the cycle and half of $X$, and set
\[
 T=X\cap V(C),\qquad f=|F\cap\bd_H X|.
\]
Each component $U$ of $H[X\setminus V(C)]$ satisfies the hypotheses of
Section~\ref{sec:attach}. In particular its vertices were available
when $C$ was chosen, since none belongs to an earlier cycle.
Cleanness gives $G[U]=H[U]$.
Write $t_U,b_U$ for the corresponding parameters. Every edge counted
in $b_U$ leaves $X$ and lies outside $F$, so $\sum_U b_U\le1$.

If $X$ were a singleton, at most one of its three incident edges could
belong to $F$. This would give $c_F(X)\ge2$. As a clean nonsingleton of
order at most $4K<P$, $X$ would be reducible if it had at most three
cut edges. Hence
\begin{equation}\label{eq:T}
          |\bd_H X|\ge4,\qquad |T|\ge f\ge3.
\end{equation}
The off-cycle edge at each vertex of $T$ either meets a component $U$,
is a chord within $T$, or spends the one possible exception in
$\bd_H X\setminus F$. An attachment counted by $t_U$ can also end at
$C\setminus T$, but that would itself spend the exception.

\subhead{Lengths at least ten}
By Lemma~\ref{lem:one}, every $U$ gives a two-edge ear. Together with
the chord bound, at most two vertices of $T$ have their off-cycle edge
inside $X$. Thus $|T|=f=3$ and the exception must be off the cycle.
The cycle would cross the cut three times, which is impossible.

\subhead{Lengths four and six}
Length four is excluded by~\eqref{eq:T}. At length six we need $f=3$,
so $|T|=3$ and the exception is on the cycle by parity. A chord would
make a triangle or a four-cycle. All three off-cycle edges at $T$
therefore go to components $U$. No other attachments are possible.
Each component needs at least three exits, since a clean two-port
component would be reducible. There is just one, of boundary three,
hence a singleton. Two attachments of the same parity on the six-cycle
give a four-cycle.

\subhead{Length eight}
Here $f=3$ or $4$. For $f=3$ the exception is on the cycle and
$|T|\in\{3,5\}$, according to the fourth edge of $F$. For $f=4$,
$|T|=4$ and there is no further cycle crossing. The retained pairs
are unsplit, and the four deleted edges all cross. Thus, up to cyclic
renumbering,
\[
                         T=\{0,1,4,5\}.
\]
In either case
\begin{equation}\label{eq:eight}
                    \sum_U(t_U+b_U)\le5 .
\end{equation}
Indeed for $f=3$ only attachments to $T$ remain, and for $f=4$ at
most one edge in this sum can fail to end at $T$. Every summand is
at least three, so there is at most one component. There is also at
most one chord. Each must be a diameter by parity and triangle-freeness,
and two diameters give an even cycle of length at most six by using
the shorter pair of joining arcs. Without a component there are too
few off-cycle edges within $X$ to account for $T$, since when $|T|=3$
the exception is on the cycle.

By~\eqref{eq:attach} the one component has order $p\le10$. Its cycles
are disjoint and odd, of length at least five, as in Lemma~\ref{lem:one}.
If it has $q$ cycles then it has $p-1+q$ edges. Thus
\[
          5q\le p=t_U+b_U-2+2q\le3+2q .
\]
The only possibilities are a tree on at most three vertices or a pentagon.
\begin{itemize}
\item A singleton cannot have three attachments by~\eqref{eq:triple}.
With two attachments it uses the exception on the exterior edge, so
$f=4$. The remaining two positions of $T$ must form a chord. They have
the same parity, leaving two of the same parity for the ear, impossible.
\item In a tree of order two, or of order three without an exterior edge
at its center, a leaf with two attachments is next to a vertex with
an attachment. Apply~\eqref{eq:triple} with $r=1$.
\item A tree of order three with the exterior edge at its center has
four attachments on its leaves. The exception is spent, so $T=\{0,1,4,5\}$.
The ears must join opposite parities and cannot join adjacent positions.
They join $0$ to $5$ and $1$ to $4$. With $01$ and $45$ they form a
six-cycle.
\item On a pentagon at least four consecutive positions have attachments.
Consecutive attached positions must have ends of the same parity on $C$,
since a three-edge path and an odd arc of length at most three would
give a shorter even cycle. Five attachments exceed one parity class.
Four would spend the exception at the remaining pentagon vertex, leaving
exactly the positions $0,1,4,5$, with two of each parity.
\end{itemize}
All cases contradict the choice of $C$. This proves the mark assertion.

\subsection{Repeated sets of marks force a substitution}\label{sec:repeat}
Fix a piece with mark set $D$. To count cycles, keep track of the union
of the two witnesses for each cycle and the marks it contains. Write
\[
 Y_i=X_i^0\cup X_i^1,\quad A_i^s=X_i^s\cap D\quad(s=0,1),\quad
 A_i=Y_i\cap D=A_i^0\cup A_i^1.
\]
Every $A_i^s$ is nonempty by Section~\ref{sec:leaf}.

If $A_i,A_j$ intersect for $i\ne j$, two chosen witnesses meet.
By Lemma~\ref{lem:nest}, after interchanging
$i,j$ if necessary, $V(C_j)\subseteq X_i^s$ for some $s$. Applying
the lemma to both halves of $C_j$ puts $X_j^0$ and $X_j^1$ inside
$X_i^s$. Neither inner shore can split $C_i$ or contain it, since
$C_i$ is a different chosen cycle and $X_i^s$ splits it. Thus both
inner shores miss $C_i$, while the outer witness $X_i^s$ meets it.
This gives the strict inclusion
\[
              Y_j=X_j^0\cup X_j^1\subsetneq X_i^s\subseteq Y_i.
\]
In particular $A_j\subseteq A_i$. By Lemma~\ref{lem:nest}, each witness
of $i$ contains both witnesses of $j$ or is disjoint from both,
according as it contains or misses $C_j$.

The distinct unions $A_i$ form a laminar family and number at most
$2|D|$. To see this, add the singleton marks and order by inclusion.
Every nonsingleton then has at least two children. For a fixed mark
union $A_i$, the corresponding $Y_i$ form a strict chain. For any index
$i$ except the innermost, choose $j$ with $Y_j\subsetneq Y_i$ in that
chain. Each witness of $i$ contains a mark of $A_i=A_j$, so it meets
at least one witness of $j$ and hence contains both. Consequently
\begin{equation}\label{eq:same}
                  A_i^0=A_i^1=A_i
\end{equation}
at every such outer index.

\subhead{Using both halves of one cycle}
Assume~\eqref{eq:same}. The symmetric difference
$W=X_i^0\mathbin{\triangle}X_i^1$ is clean. It misses every other
chosen cycle. Otherwise one of the two witnesses contains a whole
cycle $C_j$ missed by the other. Both witnesses of $j$ would then
lie in $W$ by Lemma~\ref{lem:nest}, contradicting the mark assertion.
We claim
\begin{equation}\label{eq:interface}
                  |\bd_H X_i^s|\le19\qquad(s=0,1).
\end{equation}
For $\ell=|C_i|<32$, use $\ell/2+1\le16$. For $\ell\ge32$, consider
the components $U$ of $H[W\setminus V(C_i)]$. Their vertices survive
the whole greedy sequence. All off-cycle edges in $\bd_H W$ come from
the at most two exceptions in the old cuts, so $\sum_U b_U\le2$.
Equations~\eqref{eq:triple} and~\eqref{eq:gaps} give $t_U\le2$ for
each component. Each must use at least one exception, as a clean set
of order at most $P$ with at most two exits is impossible here. Thus
there are at most two components.

Count the off-cycle edges at vertices of $W\cap V(C_i)$. At most four
go to these components, at most two incidences come from a chord, and
at most two go outside $W$. Hence $|W\cap V(C_i)|\le8$, giving at most
$16$ cycle edges in $\bd_H W$. A cycle edge crossing exactly one old
witness is counted there. One crossing both must be exceptional in at
least one old witness, since the two halves are disjoint. There are
at most two of these, and at most one off-cycle cut edge per witness.
This gives $16+2+1=19$ as claimed.

\subhead{Counting the layers}
For one fixed union, discard the innermost index if needed so that
\eqref{eq:same} holds throughout. The remaining shores $X_i^0$ form a
strict chain, since both witnesses at an outer index strictly contain
both at each inner index. Subtract its smallest member from every larger
member. The resulting nonempty sets have strictly increasing orders at
most $4K$. They are clean, so their actual cuts in $G$ equal their
cuts in $H$. Each cut has size at most $2\cdot19=38\le b_0$ by
\eqref{eq:interface}. If there were more than $Q$ sets, two would have
the same signature even with an arbitrary fixed numbering on each.
Section~\ref{sec:shore} would allow a substitution supported inside $H$.

There are therefore at most $Q+2$ indices per union, allowing for the
smallest remaining shore and the possible discarded index. Summing
over the laminar families in the different pieces proves
$a\le 2(Q+2)d$. This completes Lemma~\ref{lem:progress}.\hfill$\square$

\section{Deterministic selection and reconstruction}\label{sec:parallel}
The support of a certificate is small, but a single cycle can have
superpolynomially many certificates. Listing them would defeat the size
bound. We give a packing procedure that accesses a family through counts
of completions of partial descriptions. For walks, a single vertex can
occur many times, so we count membership by exclusion.

\begin{lemma}[Packing by prefix counts]\label{lem:pack}
Let the objects have valid binary descriptions of common length
$p=\polylog N$ and nonempty footprints of size at most $b=\polylog N$
in a polynomial-size universe. Several descriptions may specify the same
object. Suppose that in deterministic $\NC$ one can decode a valid
description, including its footprint, and count the valid descriptions
extending a given prefix whose footprints avoid an arbitrary given set.
Then a maximal family of objects with pairwise disjoint footprints can be
found in deterministic $\NC$. The construction preserves logspace uniformity
given logspace-computable bounds for the padded lengths, footprint sizes
and universe size.
\end{lemma}
\begin{proof}
Fix the forbidden set $B$ consisting of elements already used. Write
$D(s;A)$ for the count at prefix $s$ avoiding $B\cup A$. The number
incident with $i$ at this prefix is
\[
 D_i(s)=D(s;\varnothing)-D(s;\{i\}).
\]
The number incident with both $i$ and $v$ is
\[
 D_{iv}(s)=D(s;\varnothing)-D(s;\{i\})-D(s;\{v\})+D(s;\{i,v\}).
\]
The formula works also for $i=v$. Write $m_i=D_i(\varepsilon)$ for
the empty prefix. Each description contributes once at each element
of its footprint.

\subhead{One batch}
At the start of a stage set $d_0=\max_i m_i$. Stop if it is zero.
Keep $d_0$ fixed for this stage, updating the counts and the set
$I=\{i:2m_i\ge d_0\}$ after each batch. While $I$ is nonempty, consider
one independent proposal row per $i\in I$. Activate it with probability
$\rho=1/(4b^2)$ and, if active, give it a uniformly chosen incident
description. Write $U_i$ for the proposed footprint, empty if inactive.
Before thinning, the load at any element $v$ satisfies
\begin{equation}\label{eq:load}
 \sum_{i\in I}\frac{D_{iv}(\varepsilon)}{m_i}
 \le \frac{2}{d_0}\sum_{i\in I}D_{iv}(\varepsilon)
 \le \frac{2b m_v}{d_0}\le 2b.
\end{equation}
The middle inequality counts each description at $v$ at most $b$ times.
Score the batch by
\begin{equation}\label{eq:score}
 S=\sum_{i\in I}\ind[U_i\ne\varnothing]
       -2\sum_{\{i,j\}\subseteq I,\ i\ne j}|U_i\cap U_j|,
\end{equation}
where the second sum is over unordered pairs. Discard every colliding
row. Each colliding pair costs at least two in the score, so at least
$S$ active rows survive. Given an active row and its proposal, its
expected total overlap with the other rows is at most
$2b^2\rho=1/2$ by~\eqref{eq:load}. Summing over rows gives
\begin{equation}\label{eq:expect}
                     \Exp S\ge |I|/(8b^2).
\end{equation}

\subhead{Fixing a whole column of bits}
We fix one bit per row using the pairwise independent residues and
the search over open cells of Peng and Wu~\cite[Lemma~7.1]{pw}.
Here prefix counts give the branch probabilities even when a walk
visits a vertex repeatedly.

First fix all activation bits, then one description bit per active
row at a time. Given the choices so far, evaluate the conditional
expectation under independent continuations. For a row at prefix $s_i$
the next-bit probability is
$q_i=D_i(s_i1)/D_i(s_i)$, and its conditional membership probability
at $v$ is $D_{iv}(s_i)/D_i(s_i)$. For activation take $q_i=\rho$.
The expected score uses only single-row probabilities and products of
probabilities from two different rows, by expanding each intersection
as a sum over elements. Inactive rows contribute zero. For a zero count use a dummy denominator of one and mask the
state out. Indeed a zero-probability bit is never selected, even when
$q_i$ is zero or one.

Index the rows by distinct integers $1,\ldots,r$. For independent
continuous uniform $X,Y$ on $[0,1)$, set
\begin{equation}\label{eq:bits}
     B_i=\ind[\fracpart{Y+iX}<q_i],
\end{equation}
where braces denote fractional part. Each residue is uniform even
conditional on $X$. Given one residue, $X$ therefore remains uniform
and another residue differs from the given one by a nonzero integer
multiple of $X$ modulo one. Thus the bits have the required marginals
and are pairwise independent. Given the next bits, use independent
continuations again. Each term in the resulting conditional score depends
on at most two of the new bits. Its mean under~\eqref{eq:bits} is
therefore its old conditional expectation.

There is a finite deterministic search for a choice attaining at least
this mean. Draw the unit square and all lines
\[
                 y+ix=j,\qquad y+ix=j+q_i
                 \qquad(0\le j\le r+1)
\]
that meet it. The bits are constant on each open cell. Include the
square boundary in the arrangement, and take the sorted distinct
abscissas of intersections in the square. On the vertical through
each midpoint of consecutive abscissas take midpoints of consecutive
distinct ordinates, including $0,1$. Between consecutive abscissas
the order of the lines cannot change. Thus every positive-area cell
is sampled, including when lines coincide or meet at a vertex.
The boundaries have area zero. The number of candidates is polynomial.
Choose a maximum conditional score, breaking ties by a fixed index order.

\subhead{Bit complexity}
For the application $r\le N$. At a sample $(x_0,y_0)$ one needs no
division to test~\eqref{eq:bits}. Test in parallel over
$k\in\{0,\ldots,N\}$ whether
\[
                    k\le y_0+ix_0<k+q_i
\]
and take the disjunction. For a larger polynomial universe use the
corresponding polynomial bound on $r$ instead of $N$. All intersections
and midpoints can be kept as numerator-denominator pairs with positive
denominators and compared by cross multiplication.

For a fixed candidate let $D'_i$ be the positive number of completions
in the new row state, or $1$ for an inactive row. Every term of its
conditional score can be put over
$\Delta=\prod_i (D'_i)^2$. For example, setting
$P_i=\prod_{j\ne i}D'_j$, a pair numerator with denominator $D'_iD'_j$
is scaled by $P_iP_j$, and a single numerator with denominator $D'_i$
by $P_i\prod_jD'_j$. Prefix and suffix product trees compute the
$P_i$ without division. All these integers have polynomial bit length,
as the counts have at most $p+1$ bits. Multiplication of two polynomial-bit
integers takes depth $O(\log N)$ by summing shifted partial products
with carry-save triples and a final parallel carry computation. Balanced
product trees, signed sums and exact cross comparisons of the rational
scores take depth $O(\log^2 N)$ after the counts are available. The
probabilities at each step are recomputed from counts, so bit lengths
do not accumulate across columns.

\subhead{Termination}
After the last column, add the survivors and forbid their footprints.
Each surviving row removes at least its own distinct element from $I$.
No element enters $I$ during the stage. By~\eqref{eq:expect} it takes
$O(b^2\log N)$ batches to empty $I$, at which point the maximum count
is less than $d_0/2$. The initial maximum is at most $2^p$. Thus
$p+1$ stages suffice. At termination any further admissible object would
have an element of positive count, proving maximality.
\end{proof}

\subhead{Counting the certificates}
Apply Lemma~\ref{lem:pack} with current vertices as elements,
$b=b_*$, and the protected vertices initially forbidden. The shore
choices, including model indices and port numberings, form an explicit
polynomial list. To list cycles, try a starting vertex, a length at most
$L$, and a word of local port choices from three possibilities per step,
using edge-label order at each vertex. Check closure and simplicity and
try both halves. There are $O(nL3^L)$ such outer indices. Fix one
orientation for each deleted edge by vertex order. A prefix count is a sum
over compatible outer indices.

For clarity, the description begins with a fixed-width tag and outer
index. For a cycle entry, visit $e\in F$ in increasing label order.
Write $\sigma(W)$ for the string of port codes of a walk. The block
for $e$ has the following order.
\[
 \underbrace{\len(W_e),\ \sigma(W_e)}_{\text{first walk}}\ ,\quad
 \underbrace{\len(W_{e,1}),\ \sigma(W_{e,1})}_{\text{slot }1}\ ,\quad
 \ldots\ ,\quad
 \underbrace{\len(W_{e,R}),\ \sigma(W_{e,R})}_{\text{slot }R}.
\]
Use $\lceil\log_2(R+1)\rceil$ bits for each length and $R$ two-bit
ports for each port string. Live port codes are $01,10,11$. Unused ports,
inactive slots, unused blocks and the unused tail of a shore entry
are all zero. A fixed prefix thus imposes known bit restrictions at
fixed offsets, even before any lengths have been chosen.

If the forbidden set is $B$, support vertices must avoid $N_G[B]$.
This is exactly the footprint condition. Test shore and cycle vertices
accordingly, and restrict walks to the remaining vertices, with local
port numbers unchanged. For $e=uv$, step $j$ and a prospective label
$f$ at that step, let $a_{e,j}(f)$ count allowed walks in slot $j$
from $u$ to $v$ avoiding $F\cup\{f\}$. For each possible length in
parallel, check its length bits and trailing padding. Start with unit
mass at $u$, propagate counts along allowed edges with permitted port
codes at successive positions, and read the mass at $v$. Sum over
compatible lengths by a balanced tree.

For the first walk, try its length $s$ in parallel as well. Check the
length bits, trailing ports and zero blocks for all $j>s$. Use the
same recurrence in $G-F$, now multiplying a transition along $f$ at
step $j$ by $a_{e,j}(f)$. More explicitly, starting with
$z_0(w)=\ind[w=u]$, use
\[
 z_j(w)=\sum_{(x,f,w)\ \mathrm{allowed\ at}\ j}
                    z_{j-1}(x)\,a_{e,j}(f).
\]
The mass $z_s(v)$ counts all joint completions at that length, since
successive slots are independent once the first walk is known. Sum over
$s$ in parallel, multiply over $e$, and sum over outer indices. This
uses polynomial size and polylogarithmic depth even if the $R$ time
steps are unrolled. Repeated labels need no special treatment. The
products count descriptions, and the exclusions in the lemma count
vertices of the resulting footprints. Step restrictions use the port code
at the \emph{departing} vertex $x$, so the two directions of one label
may be treated differently. Even intermediate masses count partial
encodings of length $O(p)$ and have $O(p+1)$ bits.

\subhead{Number of rounds and uniformity}
Lemma~\ref{lem:progress} gives a decrease of at least
$\Omega(m/(h b_*))$ vertices in each large component in a round.
This is a multiplicative decrease with the original $h,b_*$ fixed.
Consequently $O(h^2 b_*)$ rounds suffice, including solving small
components. Run the inverse maps in reverse round order, expanding
suppressed paths before undoing substitutions. The matching on the
original graph uses the protected edge if one was specified.

There is some slack in the search bounds. One may restrict shore
enumeration to $38$ ports and use $R_0$ in place of $R$. Indeed the only
shores needed in the progress proof have two or three ports or arise
as differences in Section~\ref{sec:repeat}, and the proof of witness
existence uses only walks of length at most $R_0$. With these restrictions
$P,R_0=O(h^5)$, so both the footprint bound and the padded description
length are $O(h^{11})$. This gives $O(h^{13})$ reduction rounds.
Each round itself contains parallel packing and local computations.

The constants in the progress bound are absolute and very large.
For the finite initial orders below the absorption threshold
in~\eqref{eq:absorb}, use Section~\ref{sec:small} on the entire input.
This is a finite exception in the depth bound.
The cutoff can be a fixed constant of the generator. Equivalently one
can use the explicit test $h^2\ge 2^{16}(Q+2)$ above and a fixed larger
threshold if needed to absorb four protected vertices. In the other cases,
an invocation of that sequential routine has only polylogarithmic
input length, even with original labels. One can unroll a deterministic
polynomial-time machine on this length, using a layer per step and
indexing its cells and times in $O(\log N)$ bits. A generator need
not store a configuration. The same indexing applies to the padded
arrays of objects, prefix tests, counts and arithmetic gates. The number
of port positions in the walks is polylogarithmic, but their strings
are wires, never indices enumerating all descriptions. Reindex current
vertices and edges by parallel rank after each round, keeping the lift
tables. Boolean powering, pointer doubling, balanced trees and
comparisons of all pairs with first-index tie breaking have direct
logspace gate enumerations. All round bounds can be padded, leaving
finished instances unchanged. This proves logspace uniformity for the
prescribed-edge perfect matching algorithm.

\subsection{A well-spread matching, including crossing cuts}\label{sec:spread}
We now use the prescribed-edge construction on a collection of quotients.
Choosing the quotients requires a maximal independent set in an explicit
graph of potentially large degree. We give the short argument to keep
the resource bounds self-contained.

\subhead{Deterministic maximal independent set}
Consider an explicit simple graph with a polynomial number of vertices.
Use the marking method of Luby~\cite{luby}. At the start of every round add all isolates to the
independent set and remove them. With $M>0$ remaining edges write $d_v$
for the current degrees. Order vertices by increasing degree, breaking
ties by increasing label, and orient each edge towards higher priority.
Consider pairwise independent marks $Z_v$ of marginal probability
$p_v=1/(8d_v)$. A marked vertex survives if no higher-priority neighbor
is marked. The survivors are independent.

Call $v$ good if at least $d_v/3$ neighbors have degree at most $d_v$.
Every bad vertex has outdegree greater than $2d_v/3$, so the sum of
bad degrees is less than $3M/2$. Thus the sum of good degrees exceeds
$M/2$. For each good $v$ take the shortest prefix $A_v$, in label
order among those neighbors of degree at most $d_v$, with
$s_v=\sum_{u\in A_v}p_u\ge1/24$. The eligible neighbors have total
probability at least $1/24$ and each contributes at most $1/8$, so
$s_v\le1/6$. Consider the quadratic expression
\[
 H_v=\sum_{u\in A_v}Z_u
       -\sum_{\{u,w\}\subseteq A_v,\ u\ne w} Z_u Z_w
       -\sum_{u\in A_v}\sum_{u\to w} Z_u Z_w .
\]
The first two terms equal $t-t(t-1)/2\le1$ for $t$ marked prefix
vertices. If $t>0$ but none survives, at least one outgoing conflict
is charged. Hence $H_v$ is a lower bound on the indicator that a
prefix vertex survives. Since $\sum_{u\to w}p_w\le1/8$ for each $u$,
\[
             \Exp H_v\ge s_v-s_v^2/2-s_v/8\ge 1/32 .
\]
Use~\eqref{eq:bits} and the same finite cell search to maximize
$\sum_{v\ \mathrm{good}}d_v H_v$ over the samples. Its value is at least
$M/64$. Remove the survivors and their neighbors, adding the survivors
to the independent set. Each good vertex with a surviving prefix neighbor
is removed, and each removed edge is counted at most twice in the
degree sum of removed vertices. Thus at least $M/128$ edges disappear.
After logarithmically many rounds take all remaining isolates.
Every excluded vertex has a selected neighbor, proving maximality.

\subhead{A laminar family implies every cut equation}
Fix a connected input component on $V$. Choose a root vertex $u$, using
one endpoint of the required edge when there is one. Enumerate all
three-edge cuts by deleting triples as in Section~\ref{sec:shore},
now with no restriction on shore size. Keep the shore avoiding $u$
and remove duplicates. All these shores are odd. Two shores cross if
their intersection and both differences are nonempty. Their exterior
always contains $u$. On the explicit graph of crossings choose a maximal
independent set, giving a maximal laminar family $\mathcal L$. All trivial
cuts are present, since their oriented shores are singletons or
$V\setminus\{u\}$ and cross nothing.

For $x\in\mathbb R^{E(G)}$ write $x(A)=\sum_{e\in A}x_e$. We claim that
the equations $x(\bd T)=1$ for $T\in\mathcal L$ imply the same equation
for every three-edge cut. This is the three-edge-cut case of the
laminar span principle for tight odd cuts recorded by Svensson and
Tarnawski~\cite[Lemma~II.2]{st}. The uniform fractional matching has
full support, and its tight odd cuts are precisely the cuts of size
three. We follow the uncrossing proof of
Peng and Wu~\cite[Lemma~3.1]{pw}. Here counting six cut incidences
eliminates the correction term even for parallel edges.

Induct on the number of members of $\mathcal L$
crossed by a shore $S$. At zero crossings, maximality gives the claim.
Otherwise take $T\in\mathcal L$ crossing $S$ and define
\[
 (U,W)=
 \begin{cases}
 (S\cap T,S\cup T), & |S\cap T|\text{ odd},\\
 (S\setminus T,T\setminus S), & |S\cap T|\text{ even}.
 \end{cases}
\]
Both new shores are odd and avoid $u$. For a set of edges $A$ let
$\cutvec_A$ denote its incidence vector. Edge by edge,
\[
 \cutvec_{\bd S}+\cutvec_{\bd T}
      =\cutvec_{\bd U}+\cutvec_{\bd W}+2\cutvec_J ,
\]
where $J$ joins the two differences in the first case and joins the
intersection to the exterior in the second. Each new cut has at least
three edges. The left side has total mass six, forcing $J=\varnothing$
and both cuts to have size three.

Neither new shore crosses $T$. Any family member compatible with both
$S$ and $T$ contains their union, is disjoint from it, or lies entirely
in one of the three nonempty regions inside it. It remains compatible
with both replacements. Since every family member is compatible with $T$,
each new shore has fewer crossings than $S$. By induction
$x(\bd S)=x(\bd U)+x(\bd W)-x(\bd T)=1$.

\subhead{Quotients and lifting}
Order $\mathcal L\cup\{\{u\},V\}$ by inclusion, using $V$ as the
formal root. Each nonroot set has a unique least strict superset,
and the children of each internal node partition it. At each such
node $X$ contract its children to vertices. If $X\ne V$, contract
$V\setminus X$ to one additional exterior vertex. Drop loops, retaining
all labels between distinct parts. The resulting quotient is cubic,
since each part has precisely three outgoing edges, and it is connected
and bridgeless since every cut lifts. It has no three-edge cut with
at least two vertices on each side. Such a cut would lift to a union
of children compatible with the entire family, yet missing from it.

Solve all quotients in parallel. For the root quotient take a matching
with the required edge if specified. This edge is present since
$\{u\}$ is a child of the root. For each proper internal node store
three matchings, one requiring each possible incoming label at its
exterior vertex. In each state the unique matched edge at a child
specifies that child's state. To evaluate all states, compose these
maps from parent states to child states by pointer doubling along the
ancestor chains. The domains have size at most three, and a tree of
any height at most $|\mathcal L|+2$ takes only $O(\log N)$ doublings.

At a node output just the selected edges \emph{between children}.
An edge is thus output at most once, at the least common ancestor of its
endpoints. For a proper node, its designated incoming edge covers
one vertex inside. The chosen quotient matching supplies exactly one
exit at each child, either this incoming edge or one selected between
children. Induction from the leaves shows that all other vertices of
the node are paired internally. At the root all vertices are covered.
There is one exit at every selected shore and hence, by the cut
equations, at every three-edge cut. To forbid an edge, require a
different labelled edge at the same endpoint throughout. This completes
the proof of Theorem~\ref{thm:main}.\hfill$\square$

\subsection{Avoiding two edge labels}\label{sec:two}

\begin{theorem}[Two exclusions]\label{thm:two}
Under the hypotheses of Theorem~\ref{thm:main}, a WSPM avoiding any
two given edge labels can be constructed in logspace-uniform
deterministic $\NC$.
\end{theorem}
\begin{proof}
For ordinary matchings protect the endpoints of both labels.
Section~\ref{sec:parallel} applies unchanged, since the progress proof
allows four protected vertices. In the final cubic graph $J$ of a
component delete its forbidden set $D$, of size at most two. For every
vertex set $S$, each odd component of $(J-D)-S$ had at least three
exits in $J$. At most $2|D|$ incidences were lost, whence
\[
       3o((J-D)-S)\le 3|S|+2|D|\le 3|S|+4 .
\]
Parity gives Tutte's condition as before. The small solver and the lifts
therefore avoid both labels. This is the cubic case of Plesn\'ik's
argument~\cite{plesnik} applied after the reductions.

For the WSPM suppose the two distinct labels $e,f$ are in one component,
the other cases following from Theorem~\ref{thm:main}. Root the cut tree
of Section~\ref{sec:spread} at an endpoint $u$ of $e$ as there. The
root quotient has the two vertices $\{u\}$ and $V\setminus\{u\}$.
Call the least common ancestor of the ends of $f$ its owner. If this
is the root, avoid both labels at the root and lift as usual.

Otherwise we must pass a restriction from the owner to the root.
The key point is that \emph{one forbidden label below a node costs at
most one incoming state}. At the owner forbid $f$. More generally,
suppose a proper internal node must avoid a label $g$ between children
or at a child. For each of its three incoming labels $p$, run the
ordinary solver forbidding $g$ and $p$. Record each answer under the
incoming label that it actually uses. At least two different labels
are recorded, since for each label one of the runs avoids it. Retain
one answer per recorded label. Send the single missing label to the
parent as a prohibition at this child. If all three occur, send no
prohibition. In this latter case all ancestors below the root can
use their usual tables. The root avoids $e$ and the possible prohibition.

Only the path from the owner to the root needs this computation.
Each step is a function of four possible messages, including the empty
one. Tabulate all possibilities simultaneously, using the ordinary
prescribed-edge tables for an empty input. Pointer doubling composes
the functions up the path in $O(\log N)$ steps. The downward pass from
Section~\ref{sec:spread} now uses only recorded states. In particular
$f$ is absent where it could be output, even if a message coincides
with an incoming label several times on the path.
\end{proof}

\subhead{A path of bridge components}
As an application to ordinary matchings, the reduction of Biedl et
al.~\cite{bbdl} for a graph whose bridge tree is a path works in
deterministic $\NC$. Delete all bridges in parallel. Each remaining
component has at most two degree-two vertices, with all other degrees
three. Indeed a vertex incident to two bridges would have a third
bridge and give a node of degree three in the bridge tree. Suppress
each maximal path through degree-two vertices and forbid its new
edge. There are at most two such edges per component. Suppression
preserves bridgelessness, and a loop at a cubic vertex would force a
bridge. A component consisting only of degree-two vertices is already
covered by the bridges. Keep the resulting matchings on the cubic
vertices and add all bridges. This application needs only the ordinary
two-exclusion procedure.

\section{Meeting the four-edge bonds}\label{sec:four}

\begin{theorem}[Parallel cut covering]\label{thm:four}
In the model of Theorem~\ref{thm:main} one can construct a WSPM $M$
with one specified label required or forbidden such that
\[
               |M\cap B|\in\{0,2\}
               \qquad\text{for every four-edge bond }B .
\]
Equivalently, the complementary $2$-factor meets every three- and
four-edge bond.
\end{theorem}

This is the parallel counterpart of Boyd, Iwata and Takazawa's
Algorithm 34Cut~\cite[\S5]{bit}. We use the interlacing structure and
four-port extension principle of Kaiser and \v{S}krekovski~\cite[\S\S3--4]{ks}.
The issue for parallelism is that the choice of how to split a
contracted four-edge shore can depend on the solution inside it.
We separate the cut decomposition from these choices. At an ordinary
node the output depends on a single partition from each child. At a
node with crossing cuts we compute the possible transitions around a
cycle. Both kinds of nodes can be evaluated in parallel even on deep
trees.

\subsection{Passing through three-edge cuts}\label{sec:pass}
Use the tree of Section~\ref{sec:spread}. We show that it suffices to
solve the four-edge problem in each quotient for every required label.
Indeed the assembly already gives a WSPM, so its complement $F$ meets
each three-edge cut twice. For any quotient edge, selection in the
quotient agrees with selection in the final matching. This follows by
passing its label from the node where it is output, or rejected, down
the two relevant branches.

We spell out the uncrossing argument of~\cite[Lemma~5.1]{bit}.
Two unordered splits cross when all four regions are nonempty.
For a four-edge bond $\bd Z$, induct on the number of splits of
$\mathcal L$ crossing its split. If there are none, take the shore $Z$
avoiding $u$. Then $Z$ is a union of children of its smallest containing
node. Its cut is still a bond in that quotient, since contracting parts
on either connected shore preserves connectivity.

Otherwise let $S\in\mathcal L$ cross $Z$. Since $|S|$ is odd,
exactly one shore of the bond meets $S$ in an even number of vertices.
Take that shore as $Z$. Both shores of the bond have even order, so
the four regions
\[
 A=S\cap Z,\quad B=S\setminus Z,\quad C=Z\setminus S,\quad
 D=V\setminus(S\cup Z)
\]
have $A,C$ even and $B,D$ odd. Write $d(X)=|\bd X|$.
Submodularity and the difference inequality give
$d(A)+d(D)\le7$ and $d(C)+d(B)\le7$.
Thus $d(A),d(C)\in\{2,4\}$.
There is at least one edge between $A,C$ and at least one between
$B,D$, since both shores of $\bd Z$ are connected. The number $j$
between $A,C$ is therefore one or two, as $d(S)=3$.

At least one of $A,C$ is connected with boundary four. If $j=1$ both
are connected and $d(A)+d(C)=4+2j=6$. If $j=2$ both boundaries are
four and two edges cannot join four or more components into one.
Choose such a connected region, say $A$, interchanging $S$ and its
complement if needed. Its complement is connected too, since $C\cup D$
is a shore of a three-edge bond and $B\cup D$ a shore of $\bd Z$.
Thus $\bd A$ is a four-edge bond and $d(D)=3$. The bond $\bd A$
crosses fewer members of $\mathcal L$ than $\bd Z$. Indeed a split
compatible with both crossing splits has a shore contained in one
corner, and $\bd A$ no longer crosses $\bd S$. The induction
hypothesis and submodularity for $d_F(X)=|\bd X\cap F|$ give
\[
 d_F(Z)+2=d_F(Z)+d_F(S)\ge d_F(A)+d_F(D)\ge4 .
\]
This proves the reduction.

\subsection{The structure within a quotient}\label{sec:ring}
Write $J$ for a connected cubic quotient with no nontrivial three-edge
cut. We will require a given edge in its matching. For $|V(J)|\le8$
one may use exhaustive search. Here is a direct justification of this
base case. A bond of size four could be contained in a matching only
if each shore has at least four vertices. At order eight such a bond
then consists of four independent edges joining two squares, since
each connected shore is $2$-regular. Identify corresponding square
vertices via these edges. If the required matching edge joins the
squares, the squares share a pair of disjoint adjacencies on the four
indices. Delete one common adjacency missing the required index from
both squares and join the two resulting paths at their ends. If the
required edge lies on a square, take all four joining edges and one
alternating pair on each square, avoiding the required edge and
choosing distinct pairs of indices on the two squares. In either case
the resulting Hamiltonian cycle omits the required edge and meets
every bond. If there is no potentially offending bond, use the ordinary
solver.

Assume henceforth $|V(J)|>8$. Then $J$ is three-edge-connected.
Otherwise, on a side of a two-edge cut with at least four vertices,
removing a boundary vertex from the shore gives a nontrivial three-edge
cut. The vertex has just one exit, since the two edges of a two-edge
cut cannot share an end in a bridgeless cubic graph.

A four-edge cut is now automatically a bond. Call it \emph{proper}
when each side has at least four vertices. All other four-edge cuts
have a two-vertex side and cannot be contained in a matching. View
each proper cut as an unordered split. Call it \emph{strong} if it
crosses no proper split. Orient all strong splits away from an endpoint
$u$ of the required edge and build their inclusion tree with all
singletons and the full set, just as for three-edge cuts.

At an internal node $X$ the parts are its children and, for a proper
node, the exterior $V(J)\setminus X$. Every proper split that is
not strong is displayed at exactly one node, meaning that each of its
sides is a union of at least two parts there. Indeed take the smallest
node containing the side away from $u$. Compatibility with strong
splits makes this side a union of children. A single part on either
side would give a strong split or a singleton. Splits displayed at
different nodes are compatible.

\begin{lemma}[Cyclic order at a crossing]\label{lem:ring}
If any split is displayed at a node, its parts can be grouped into
$t\ge4$ nonempty blocks in cyclic order. Each block is one nonsingleton
part or two adjacent singleton vertices. Each consecutive pair of
blocks is joined by exactly two edges, with no other interblock edges.
The displayed splits are precisely the intervals with at least two
blocks on either side. The blocks and their order can be found in
deterministic $\NC$.
\end{lemma}
\begin{proof}
We give the details of the cyclic structure used in the proof of
Kaiser and \v{S}krekovski~\cite[\S4]{ks}, since the algorithm must
recover it from the original cuts.

A displayed split crosses another displayed split at the same node. The four corners
of two crossing proper splits all have the same parity. Opposite
corners have boundary sizes summing to at most eight. If all are
odd, each nonsingleton has boundary at least five. A singleton would
have two adjacent nonsingleton corners, opposite to each other, since
each side of each split has size at least four. This also contradicts
the bound of eight. Hence all corners are even and each has boundary
four. Equality in both cut inequalities excludes diagonal edges.
The four consecutive edge counts are all two, since adjacent counts
sum to four and opposite counts sum to four. This gives an initial
cyclic partition into connected even blocks, each a union of parts.

Take such a partition with the largest possible number $t$ of blocks.
Every cyclic interval of two through $t-2$ blocks is a proper split.
For any proper split with side $Y$, its intersection with each such
interval has even order, by the corner argument in the crossing case
and by parity in the compatible case. For $t\ge5$ subtract intervals
of lengths three and two to obtain even intersections with each
individual block. For $t=4$ the four intersection sizes have the same
parity, and at least one block has size at least four since $|V(J)|>8$.
That block itself defines a proper split, giving even parity again.

Suppose $Y$ splits a block and also splits its exterior. In each
split block the two nonempty pieces have boundary at least four
each. Since the block has boundary four, at least two internal edges
cross $\bd Y$. Thus at most two blocks split. With one split block,
the remaining path of blocks has at least one change of side, costing
two edges. With two split blocks the internal edges already cost
four. In both cases each split block has exactly two crossing edges
inside it, and all its links to its neighbors respect the sides of
$Y$. Each of its two pieces has boundary four, two edges to the other
piece and two edges to neighboring blocks. Each is connected since
two components would need six exits. At least
one neighbor is unsplit, so both links to that neighbor go to the same
piece, and both links to the other neighbor go to the other piece.
This refines the cyclic order. The refinement respects all parts,
since a split cutting a nonsingleton part must have one side inside
that part and could not split the exterior of the block. This
contradicts maximality.

Consequently every block of size at least four defines a strong split
and is one part. A two-vertex block consists of two singletons joined
by one edge. No displayed split can divide a block. Its four edges
allow just two changes of side around the cycle. Conversely each
interval specified in the lemma crosses another such interval and is
displayed here.

For the algorithm, two vertices lie in the same block exactly when
no displayed split separates them. The intervals above distinguish
all distinct blocks. Test these equivalences in parallel, recover
adjacency from the edges, and order the cycle by pointer doubling
from a fixed oriented link. No maximal refinement search is needed.
\end{proof}

\subsection{A table of five matching choices}\label{sec:tables}
Each proper internal node $X$ has four ports. We specify a partition
of these labels into pairs $P,Q$ and supply a matching inside $X$ for
each of the following sets of matched ports:
\[
          \varnothing,\qquad \{p,q\}\quad(p\in P,\ q\in Q).
\]
Together with the selected ports the matching covers each vertex of
$X$ once. No proper four-edge cut with a shore contained in $X$ is
entirely matched. Only these five choices are promised. They are the
matching complements of the extension sets at a degree-four vertex
in~\cite[\S4]{ks}. The root instead needs one complete matching
containing the specified edge, which is incident to the singleton
child $\{u\}$.

\subhead{Nodes with no displayed split}
Represent each nonsingleton child by two adjacent vertices, attaching
the ports in its two groups to the respective vertices. Every perfect
matching uses either the joining edge or one port from each group.
The child's table suffices for lifting. For a proper node represent
the exterior in exactly the same fashion, trying all three partitions.

Every auxiliary graph so obtained is loopless, cubic and bridgeless.
Connectivity follows from the connected representatives. A cut
consisting of one original edge would lift to such a cut in $J$.
A new joining edge has a bypass because the exterior of the represented
part is connected in $J$ and stays connected after the other parts
are replaced. This reasoning holds for every choice of partitions.

At the root use the ordinary prescribed-edge solver. At a proper
node require the exterior joining edge to obtain the empty set of
matched ports. To find enough pairs use the square argument
of~\cite[Lemma~5.2]{bit}. For each ordered pair $a,b$ of distinct
ports put them on the same exterior vertex and require $a$.
The matching selects a second port different from $b$. The graph
on the four ports with the obtained pairs as edges has minimum degree
at least two. Its missing pairs form a matching. Complete these missing
pairs to a partition into two pairs, leaving all four cross pairs
available. Discard the exterior representative and retain the
corresponding local solutions. At such a node all proper cuts still
to be checked lie inside a child or are the child boundaries.

\subhead{Nodes with a cyclic order}
A block of two singleton vertices has the same table, grouping its
ports by endpoint. Each other block except the exterior is a child
with a table. Call the two edges between consecutive blocks a link.
We will never match both edges of more than one link. Since every
displayed cut is the union of two links, this suffices.

At a block distinguish the left and right links. If its two port
groups are exactly the two links, all four ways of matching one
left and one right edge are allowed. Otherwise the allowed one-to-one
choices give a bijection between the two links, and the block also
allows both edges on either link alone. In either case the empty
choice is allowed.

At a proper node remove the exterior block, leaving a chain. We need
a table on its two end links. The all-empty choice works. If some
block allows all four one-to-one choices, their composition along the
chain allows all four end pairs, one edge at each end. If every block
gives a bijection, composition gives two such pairs. We can also take
both edges of either end link alone, using the empty choice elsewhere.
These four pairs form a four-cycle on the ports. Its two color
classes give the required partition. Figure~\ref{fig:ring} illustrates the second case.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\foreach \i in {0,1,2}{
  \pgfmathsetmacro{\z}{2.25*\i}
  \draw[rounded corners=4pt,fill=pale,draw=sea!55] (\z+.32,-.17) rectangle (\z+1.9,1.03);
  \foreach \y in {0.08,0.78}{
    \draw[ink,thick] (\z,\y)--(\z+.32,\y);
    \draw[ink,thick] (\z+1.9,\y)--(\z+2.25,\y);
    \fill[ink] (\z+.32,\y) circle(1.9pt);
    \fill[ink] (\z+1.9,\y) circle(1.9pt);
  }
  \ifnum\i=1
   \draw[sea,line width=1.3pt] (\z+.32,.08)--(\z+1.9,.08) (\z+.32,.78)--(\z+1.9,.78);
  \else
   \draw[sea,line width=1.3pt] (\z+.32,.08)--(\z+1.9,.78);
   \draw[sea,line width=1.3pt,preaction={draw=pale,line width=4.6pt}] (\z+.32,.78)--(\z+1.9,.08);
  \fi
}
\foreach \lab/\y in {a/.78,b/.08}{\node[left] at (0,\y) {$\lab$};}
\foreach \lab/\y in {c/.78,d/.08}{\node[right] at (6.75,\y) {$\lab$};}
\draw[-{Stealth[length=5pt]},ink,thick] (7.55,.43)--(8.45,.43);
\draw[sea,line width=1.3pt] (9.3,.92)--(10.65,.92)--(10.65,-.06)--(9.3,-.06)--cycle;
\foreach \lab/\x/\y/\dir in {a/9.3/.92/left,c/10.65/.92/right,b/9.3/-.06/left,d/10.65/-.06/right}{
\fill[ink] (\x,\y) circle (2.3pt);
\node[\dir] at (\x,\y) {$\lab$};}
\end{tikzpicture}
\caption{Each line inside a block denotes an allowed pair of ports. The two swaps cancel, giving $ac$ and $bd$. Either $ab$ or
$cd$ can be taken alone. The cycle at right records the four available
pairs, with port groups $\{a,d\}$ and $\{b,c\}$.}
\label{fig:ring}
\end{figure}

At the root the block containing $u$ consists of two singleton
vertices. If its internal edge is required, take all links empty.
For a required link edge, if some block allows all four transitions,
the relation around the cycle starting at that link is full. Indeed
every other relation is full or a bijection. Choose a transition
sequence returning to the required edge. If all relations are bijections,
take both edges on the required link alone. These rules meet every displayed cut
in at most two matching edges. In all cases child tables enforce
the remaining cuts. Compositions of the two-by-two Boolean relations
use balanced products, recording an intermediate index for each
successful entry to recover the choices.

\subsection{Parallel evaluation and consequences}\label{sec:eval}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:four}]
Enumerate cuts by deleting up to four labels, testing connectivity
on each side. All crossing, inclusion and partition tests use explicit
polynomial lists. Classify internal nodes by
$\lfloor\log_2 |X|\rfloor$. A node has at most one child of the same
class, so the nodes in a class form disjoint chains. Process classes
in increasing order. The partitions sent by lower classes are already
known. For the one possible same-class child try all three partitions
in parallel. Use fixed label order to make every choice deterministic.

The resulting function on three possible partitions can be composed
up each chain by pointer doubling. Only the partition is needed to
compute the parent's table. A trial for a hypothetical partition
stores instructions for the child, never a copy of its subcomputation. Store for each entry the selected local
edges and the table index requested from each child. Once the root
answer is chosen, compose these maps down the tree as in
Section~\ref{sec:spread}, outputting each original edge at the node
separating its ends. There are $O(\log N)$ classes. In each class
all ordinary solver calls are in parallel on polynomially many
graphs of order $O(N)$. The chain and relation operations use
logarithmic numbers of doubling steps on constant-size tables.
All arrays can be indexed by a constant number of vertex, cut,
class and port indices. The bounds and logspace uniformity therefore
follow from Section~\ref{sec:parallel}. Apply the construction to
all required states of the three-edge quotients in parallel and use
Section~\ref{sec:pass}. Requiring an alternative label at the same
endpoint again suffices to forbid one.
\end{proof}

\subhead{Why two exclusions stop at three-edge cuts}
Add the four diameters to the cycle $0,1,\ldots,7,0$ and forbid
$04$ and $26$. Every even-indexed vertex must be matched to an
odd-indexed vertex on the cycle. Thus no diameter is used, and only
the two alternating matchings remain. They are exactly the bonds of
the shores $\{0,3,4,7\}$ and $\{0,1,4,5\}$. Each shore and its
complement induce squares. Consequently neither matching satisfies
Theorem~\ref{thm:four}. In fact the uniform fractional matching cannot be
a convex combination of matchings obeying both cut conditions on
this graph. Every such matching uses at least one of $04,26$, but
their uniform weights sum to $2/3$. For the three-edge condition
alone two exclusions are best possible already at a single vertex
of degree three.

\begin{corollary}[Even subgraphs]\label{cor:even}
In any finite loopless multigraph, logspace-uniform deterministic
$\NC$ constructs an even subgraph meeting every bond of size three
or four. It can omit one specified edge.
\end{corollary}
\begin{proof}
This gives a parallel form of the cut-covering result
of~\cite{ks}. Work component by component. Split each vertex of degree $d>3$ into a path on
$d-2$ vertices, giving each end two original incident edges and
each interior vertex one, in label order. A bond lifts unchanged by
placing each path wholly on its old side. Projection of an even
subgraph preserves degree parity by summing over the path.

Delete bridges. A bond of size at least two lies in one remaining
component and stays a bond there. Indeed no bridge belongs to it,
and within either shore any simple path between vertices in the same
remaining component avoids bridges. Equivalently one may split off
bridge sides one at a time, since a bond cannot have edges on both
sides of a bridge. Ignore isolated vertices and components that are
cycles. In each other component suppress the degree-two paths.
The result is loopless bridgeless cubic as in Section~\ref{sec:cert}.
No parity assumption on the path lengths is needed for an even subgraph.
A bond of size at least three uses at most one edge per path, since
two would contain a smaller cut. It therefore projects to a bond
of the same size, with both shores still connected. Take the
complementary factor from Theorem~\ref{thm:four} and expand every
selected path in full. If a specified edge lies on such a path,
require its compressed label in the matching. All operations use
parallel connectivity, ranks and pointer doubling on a graph of
linear size in the input list.
\end{proof}

\section{The cost of unrestricted exclusions}\label{sec:boundary}

Forbidding two labels is different from specifying a matching of
arbitrary size to be avoided. Dahlhaus and Karpinski~\cite{dkreg}
relate general perfect matching to unweighted matching on unrestricted
regular graphs. Bampis et al.~\cite[Theorem~3.1]{bampis} encode
bipartite matching by costs in cubic bipartite graphs. We allow
general inputs and use only disjoint forbidden edges. The host has
no small cut on which either of our cut conditions could be violated.

\begin{theorem}\label{thm:boundary}
Let the input be a connected simple cubic graph in which every cut
of size at most four has a side of at most two vertices, together
with a matching of forbidden edges. Consider perfect matching
subject to avoiding those edges. General perfect matching decision
reduces to decision on these inputs, and general perfect matching
search reduces to search on them, by logspace-uniform deterministic
$\NC$ reductions. The output graph has $O(|V|+|E|)$ vertices and
edges for an input graph $(V,E)$. On these hosts every perfect matching already obeys
both cut conditions of Theorem~\ref{thm:four}.
\end{theorem}
\begin{proof}
Deleting the forbidden edges gives both reverse reductions.
For the forward reductions, we may start with a connected simple
graph of positive even order. Discard loops.
Parallel copies can be identified and one representative saved.
An odd component certifies failure. Otherwise join successive even
components by bridges, which cannot occur in a perfect matching by
parity. For the empty input or a detected failure, run the construction
below on a single edge or a three-leaf star, respectively.

We use a cyclic variant of the alternating path replacement
in~\cite{dkreg}. Replace each vertex of degree $d$ by a cycle of length $2d+27$,
attaching its old incidences at positions $0,2,\ldots,2d-2$.
The odd cycle needs at least one external match. If it used two or
more, consecutive used positions in the linear order would leave
an odd number of intervening vertices that must be paired internally.
One external match always extends by pairing consecutive vertices on
the remaining path.
The resulting connected simple graph $H$ has even order, degrees two
and three, and $m>24$ edges. The additive constant only provides
room for the ordering below.

Subdivide every edge of $H$ twice to obtain $K$. A perfect matching
uses both end edges or just the middle edge of each resulting path.
Thus this operation preserves feasibility in both directions.
Add a disjoint cycle $D$ with one position for each degree-two vertex
of $K$ and join that vertex to its position by a spoke. The spokes form
the forbidden matching. There are $2m+q$ positions, where $q$ counts
degree-two vertices of $H$. Since $H$ has even order and an even
number of odd-degree vertices, $q$ is even. Hence $D$ can be matched
internally, and avoidance is equivalent to matching $K$.

We choose the order on $D$ with two properties:
\begin{enumerate}
\item The two subdivision vertices of each edge have antipodal positions.
\item Adjacent degree-two vertices of $K$ have positions at cyclic
distance at least three.
\end{enumerate}
In each half place a list of $m$ subdivision vertices, one per edge
in the same order in both halves, followed by half of the $q$ old
degree-two vertices. Both types of list have length at least three,
since each replacement cycle contributes $d+27$ degree-two vertices.
Rotate the two edge lists by the same offset.
Besides the antipodal pairs, the only adjacencies to check are between
an old vertex and a subdivision vertex. Across the four list boundaries
there are at most twelve position pairs at distance one or two
(one at distance one and two at distance two per boundary). Each
rules out at most two offsets, one per edge at the old vertex.
Try all $m$ offsets in parallel.

We verify the cut bound. If $D$ is on one side, the other side $U$
lies in $K$ and contains at most four subdivision vertices, by the
spokes. It induces a forest, since a cycle in $K$ uses at least six
subdivision vertices. For nonempty $U$ its boundary is at least
$3|U|-2(|U|-1)=|U|+2$.

If $D$ is split, let $a$ count crossing edges of $K$ and $b$ crossing
spokes. With $a=0$, connectivity of $K$ puts all of it on one side,
and at most two vertices of $D$ lie opposite. Otherwise $D$ contributes
exactly two edges, so each side on $D$ is an interval and $a+b\le2$.
For $a=1$ the cut in $K$ is on a subdivided bridge of $H$. Each side
of that bridge contains a cycle, by minimum degree two. Thus each side
contains at least two complete antipodal pairs of subdivision vertices.
With $b\le1$ each interval on $D$ must still contain an antipodal
pair. This is impossible since each such interval contains more than
half the positions.

Finally suppose $a=2$ and $b=0$. Take the side whose interval on
$D$ has at most half the positions. It contains no antipodal pair.
Since no spoke crosses, the corresponding set in $K$ contains
at most one subdivision vertex of each old edge. It induces a forest
with at most one old vertex per component. A tree component $T$ has
$2+\sum_{v\in T}(\deg_K(v)-2)$ exits in $K$. Thus there is just
one component and all its vertices have degree two in $K$. It is a
path with at most one subdivision vertex on either side of the
possible old vertex, hence at most three vertices.
Its spoke positions form exactly the corresponding interval on $D$.
Two adjacent path vertices in that interval would contradict the
distance condition. Hence this side consists of a single vertex of
$K$ and its position on $D$.

The host is simple and cubic. A one-vertex side has boundary
three and a two-vertex side has boundary at least four. A perfect
matching meets the first boundary once and the second in zero or two
edges. Thus the cut conditions are automatic. Connectivity tests, ranks,
the offset checks and the projection of a solution have logspace-uniform
$\NC$ implementations. The lengths of all replacement cycles sum to
$O(|V|+|E|)$ for the original input, as do the subsequent additions.
\end{proof}

In particular, assigning cost one to the spokes and zero elsewhere
makes even the zero-optimum test for a weighted WSPM at least as hard
under these reductions as general perfect matching decision. The
search reduction uses a returned matching. It does not presume a
parallel reduction from search to decision.

\section*{Verification and scope}
The companion Lean~4 development proves, for each label of a connected
bridgeless loopless cubic multigraph, the existence of a WSPM containing
it and of one avoiding it. It also proves local substitution and
certified deletion results, a matching lift given the chain decomposition,
and the laminar cut equations for integer edge vectors. Its progress
results include the shortest-cycle cases under explicit hypotheses
on the available vertices and small cuts. The derivation of those
hypotheses from maximality is part of the proof in Section~\ref{sec:progress}.

The formal walk identity sums products of weights with step and
edge-label restrictions. The directional port tests, joint prefix
encoding and deterministic assembly are supplied in Section~\ref{sec:parallel}.
The circuit bounds, the two-exclusion construction, the four-edge
algorithm, Corollary~\ref{cor:even} and the reduction in
Theorem~\ref{thm:boundary} are proved on paper. No part of the
argument requires an external certificate or a catalogue of graphs.

The accompanying Python program compares the reductions with exact
small matching and connectivity searches. It enumerates vertex-labelled
loopless cubic multigraphs through order six and simple cubic graphs
of order eight. On connected bridgeless inputs it tests prescribed
lifts and alternating deletions in detail through order six and on a
fixed sample at order eight. The other eight-vertex cases are tested
for label coverage by WSPMs. Separate tests compare weighted walk
counts with explicit encodings, integrate residue cells with rational
arithmetic and check packing on explicit families.

The procedures in Theorems~\ref{thm:two} and~\ref{thm:four} are checked on connected
bridgeless inputs through order six and on examples with nested cuts
and cyclic tables. These tests use serial tree traversal, exhaustive
local matching search and direct enumeration of small ring assignments.
They neither generate the uniform circuits nor establish asymptotic
progress. No theorem depends on the tests.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript preparation and editing.

\end{document}